\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[a4paper,margin=30mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Thomas Giarrizzi},pdftitle={Dimension and embeddings into sums of Lipschitz-free spaces},
 pdfsubject={Functional analysis},pdfkeywords={Lipschitz-free space, dimension, nuclear operator}}
\allowdisplaybreaks[2]
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\F}{\mathcal F}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Hh}{\mathcal H}
\newcommand{\eps}{\varepsilon}
\newcommand{\wh}{\widehat}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,d}
\newcommand{\pair}[2]{\langle #1,#2\rangle}

\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Id}{Id}
\newcommand{\nuc}{\mathrm{nuc}}
\title[Dimension and embeddings of free spaces]{Dimension and embeddings into sums\\ of Lipschitz-free spaces}
\author{Thomas Giarrizzi}
\email{thomas.giarrizzi@ens.psl.eu}
\date{}
\subjclass[2020]{Primary 46B03, 46E15. Secondary 46B10, 46B20, 47B10}
\keywords{Lipschitz-free space, linear embedding, affine dimension, weakly null sequence, nuclear operator}
\begin{document}
\begin{abstract}
Let $X$ be an infinite-dimensional real normed space. We prove that
its Lipschitz-free space $\F(X)$ does not embed isomorphically into any $\ell_q$-sum of spaces
$\F(E_j)$ with $1\le q<\infty$ and $\dim E_j<\infty$, even when the
dimensions are unbounded. In particular this gives a negative answer
to the question of Candido, C\'uth and Doucha at the endpoint $p=1$
by excluding an embedding of $\F(\ell_1)$ into the $\ell_1$-sum
of the spaces $\F(\ell_1^n)$.
We construct a normalized weakly null sequence in $\F(X)$ that
every bounded operator into any such sum sends to zero in norm.
For any countable family of these operators we also find a
common complemented copy of $L^1[0,1]$ on which all the restrictions
are nuclear. For $X=\ell_p$, $1\le p<\infty$, the copy can be chosen
isometric and the projection contractive. For convex sources we obtain
an exact affine dimension criterion when the summands are free spaces
over products of Euclidean spaces with metric spaces whose completions
are purely $1$-unrectifiable.
\end{abstract}
\maketitle

\section{Introduction}

How much of a Banach space can one recover from its
finite-dimensional sections? For Lipschitz functions this question
has a particularly striking answer. On $\ell_1$, for example, the
Banach space of scalar Lipschitz functions vanishing at zero is
isomorphic to the space of uniformly Lipschitz families on the
coordinate sections, each member vanishing at zero. What happens
to the point evaluations under such an isomorphism?

We work over the real field throughout. For a pointed
metric space $(M,o)$, let $\Lip_0(M)$ be the real
Banach space of Lipschitz functions vanishing at $o$, with the
Lipschitz constant as norm. Its canonical predual is
\[
  \F(M)=\overline{\spn}\{\delta_x:x\in M\}\subset\Lip_0(M)^*,
  \qquad \delta_x(f)=f(x).
\]
The map $x\mapsto\delta_x$ is an isometry. Every Lipschitz map
$f$ from $M$ into a Banach space with $f(o)=0$ extends uniquely
to a bounded linear operator on $\F(M)$ along this isometry. Thus the position of the point evaluations in the
dual of $\Lip_0(M)$ determines the natural predual and with it the
linear space through which all these maps factor.

We write $\simeq$ for linear isomorphism and $\hookrightarrow$ for
isomorphic linear embedding. For $1\le p<\infty$ put
\[
  Y_p=\Big(\bigoplus_{n=1}^{\infty}\F(\ell_p^n)\Big)_{\ell_1}.
\]
Candido, C\'uth and Doucha \cite[Theorem~3.1 and Question~8]{CCD}
proved that $\Lip_0(\ell_p)\simeq Y_p^*$ and asked whether
$\F(\ell_p)\simeq Y_p$ for some, or even every, $p$ in this range.

Mason \cite[Corollary~4]{M} proved nonisomorphism for
$1<p<\infty$ using the Dunford--Pettis property. His
Problem~4 asks whether $\F(\ell_1)$ has this property and, if so,
whether it is isomorphic to $Y_1$. Hamad \cite[Theorem~1]{HD}
answered the first part affirmatively. The space $Y_1$ also has
the property by Mason's Euclidean theorem \cite[Theorem~1]{M}
and stability under $\ell_1$-sums, recalled in Section~\ref{end}.
Thus the same invariant cannot distinguish the two spaces at the
endpoint.
We show that for every $1\le p<\infty$ the predual on the whole
space cannot even be embedded in the sum of the preduals on the
sections.
In dual terms,
every bounded linear surjection $Y_p^*\to\Lip_0(\ell_p)$ must fail to be
weak-star continuous for the canonical preduals
(Corollary~\ref{dual}).

\begin{main}\label{mainA}
Let $X$ be an infinite-dimensional normed space, let
$(E_j)_{j\in J}$ be any family of finite-dimensional normed spaces
and let $1\le q<\infty$. Then
\[
  \F(X)\not\hookrightarrow
  \Big(\bigoplus_{j\in J}\F(E_j)\Big)_{\ell_q}.
\]
In particular $\F(\ell_p)\not\hookrightarrow Y_p$ for every
$1\le p<\infty$.
\end{main}

To see why the direction of the embedding matters, partition the
coordinates of $\ell_1$ into successive blocks of lengths $1,2,\ldots$.
Let $i_n$ and $\pi_n$ denote insertion into and restriction to the
$n$th block. Define
\[
  D:Y_1\longrightarrow\F(\ell_1),\qquad
  D(\mu_n)=\sum_n\wh i_n\mu_n,
  \qquad
  B\delta_x=(\delta_{\pi_nx})_n .
\]
Here $\wh i_n$ is the linearization of $x\mapsto\delta_{i_nx}$.
The series for $D$ converges absolutely and $\|D\|\le1$. The
formula for $B$ gives a contraction $\F(\ell_1)\to Y_1$, since
\[
  \sum_n\|\delta_{\pi_nx}-\delta_{\pi_n y}\|
          =\sum_n\|\pi_n(x-y)\|_1=\|x-y\|_1.
\]
On an evaluation in the $n$th summand the composition $BD$ has
only one possibly nonzero coordinate, equal to the original
evaluation. Density gives $BD=\Id$. Thus $D$ is an isometry and
$DB$ is a contractive projection onto its range.

Hamad \cite[Theorems~1 and~2]{H} proved that $\F(\R^m)$ embeds into
$\F(\R^r)$ exactly when $m\le r$, using oscillations in almost every
direction. If the dimensions in Theorem~\ref{mainA} are unbounded,
each $\F(\R^m)$ embeds into some summand. We must test all summands
with the same vectors. We adapt the representation and localization
argument of \cite[Lemmas~4 and~5]{H} on a single compact subset of
the source. The distinction is important even when there are only
countably many summands. Coordinatewise convergence to zero need
not imply convergence to zero in the norm of the sum.

A metric space is \emph{purely $1$-unrectifiable} if the image of
every Lipschitz map from a subset of $\R$ into it has zero
one-dimensional Hausdorff measure. We give products the sum metric.
We take the source and target spaces and the summand index set
$J$ to be nonempty. The symbol
$\R^0$ denotes a singleton. We write $d=\dim_{\mathrm{aff}}C$ for the affine dimension
of a convex set, using $d=\infty$ for all infinite dimensions.

\begin{main}\label{mainB}
Let $C$ be a convex subset of a real normed space, $1\le q<\infty$,
and let $r_j$ be nonnegative integers. Suppose that the completion
of each $U_j$ is purely $1$-unrectifiable. For
\[
   Z=\Big(\bigoplus_{j\in J}\F(\R^{r_j}\times U_j)\Big)_{\ell_q}
\]
the following are equivalent.
\begin{enumerate}
\item $\F(C)$ embeds isomorphically into $Z$.
\item $\F(C)$ embeds as a complemented subspace of $Z$.
\item $d\le r_j$ for some $j\in J$.
\end{enumerate}
\end{main}

For a single target $\R\times\Z^m$ with $m\ge0$, Kania and
K\k akol \cite[Theorem~B]{KK} already excluded embeddings of
$\F(\R^k)$ for every $k\ge2$.
The factor $U_j$ in Theorem~\ref{mainB} may have infinite Hausdorff
dimension. When $d=\infty$ and $r_j=j$, one has
$\sup_j r_j=d$ but no embedding.

\subsection*{The operator statement}
For $d\in\N\cup\{\infty\}$, where $\N=\{1,2,\ldots\}$, we impose the following condition on a
metric space $Y$.
\begin{quote}
\hypertarget{condition}{\textup{($\mathcal C_d$)}}\quad
The completion of $Y$ has a countable Borel cover. Each member
embeds bi-Lipschitzly into a product $H\times U$, where
$\Hh^m(H)=0$ for some \emph{finite} integer $1\le m\le d$
and $U$ is purely $1$-unrectifiable.
\end{quote}
Here $\Hh^m$ denotes $m$-dimensional Hausdorff measure. All the
data, including $m$, can vary with the member of the cover.
For instance, $(\mathcal C_\infty)$ holds if the completion is
a countable union of Borel sets of finite Hausdorff dimension.
In that case take $U$ to be a singleton. In Theorem~\ref{mainB}, if $r_j<d$, we take
$m=r_j+1$ and $H=\R^{r_j}$.

Recall that $A:E\to F$ is nuclear if
$Ax=\sum_k x_k^*(x)y_k$ with
$\sum_k\|x_k^*\|\,\|y_k\|<\infty$. The infimum of these sums is
$\|A\|_{\nuc}$. Put $L^1=L^1[0,1]$ with Lebesgue measure.

\begin{main}\label{mainC}
Let $C$ be a convex subset of a real normed space with
$1\le d=\dim_{\mathrm{aff}}C\le\infty$.
Consider targets of the form
\begin{equation}\label{target}
  Z=\Big(\bigoplus_{j\in J}\F(Y_j)\Big)_{\ell_q},
  \qquad 1\le q<\infty,\quad Y_j\text{ satisfying }(\mathcal C_d).
\end{equation}
\begin{enumerate}
\item There is a normalized weakly null sequence $(u_n)$ in
$\F(C)$ such that $\|Tu_n\|\to0$ for every bounded linear map
$T:\F(C)\to Z$ and every target \eqref{target}.
\item For every sequence $T_k:\F(C)\to Z_k$ of bounded linear
maps into such targets and every $\eps>0$, there are operators
$U:L^1\to\F(C)$ and $V:\F(C)\to L^1$ such that
\[
 VU=\Id,\qquad \|U\|\le1,\qquad \|V\|\le1+\eps,
\]
and all $T_kU$ are nuclear. For any prescribed finite set
$F\subset\N$, one may also require
$\big\|T_k|_{U(L^1)}\big\|_{\nuc}<\eps$ for all $k\in F$.
If $d<\infty$ or $C=\ell_p$ with $1\le p<\infty$, one may take
$\|V\|=1$.
\end{enumerate}
\end{main}

In (i) the sequence is chosen before the targets. In (ii) the
subspace depends on the family and $UV$ is a projection onto it.
The order of choices is central. A fixed parameter outside a
countable exceptional set gives decay for a prescribed operator.
One can therefore choose a single parameter for a countable family
and use binary digits of the resulting phase to prove (ii).
For (i) one must allow for all operators at once. We vary the
parameter on small intervals of the first coordinate and average
the resulting estimates. For $d\ge2$, Section~\ref{end} gives, for each fixed parameter,
an operator into an admissible target detecting that parameter.

Here is the mechanism behind the countable exceptional set.
A divided-difference representation of the operator produces,
at almost every point of a suitable measure space, a proper
subspace of $\R^m$. A two-variable integration by parts forces
the relevant oscillatory terms to align, in the sense of
\eqref{relation}, with the chosen direction. We choose directions
on a rescaled moment curve. A proper subspace meets this curve
in at most $m-1$ points, so only countably many directions can
belong to the field of subspaces on sets of positive measure.

\subsection*{Free spaces and the embedding statements}
We record the conventions used throughout \cite{GK}. For any two
points $x,y$ of $M$ the identity
$\|\delta_x-\delta_y\|=d_M(x,y)$ follows by testing on a distance
function. Consequently a functional on $\F(M)$ is represented
by its values on the evaluations, giving $\F(M)^*=\Lip_0(M)$
isometrically. If $f:M\to E$ is Lipschitz and $E$ is Banach,
the rule $\wh f\delta_x=f(x)-f(o)$ defines a bounded linear
operator of norm $\Lip(f)$. Indeed, testing finite sums against
$e^*\in B_{E^*}$ reduces the upper bound to the definition of the
free space norm, and differences of evaluations give the reverse
bound. For a metric target we first compose with its evaluation map.

This convention respects composition. A change of base point
amounts to subtracting the new base evaluation from each evaluation
and is isometric. We therefore pair freely with scalar functions
modulo constants. By the scalar Lipschitz extension theorem the
inclusion of $K\subset M$ induces an isometry of $\F(K)$ onto the
closed span of $\delta_x-\delta_y$ with $x,y\in K$. In particular
$\F(M)$ and the free space of the completion agree by density.
Finally, pointwise convergence on norm-bounded subsets of
$\Lip_0(M)$ implies weak-star convergence, by testing first on the
span of the evaluations and then using density.

\begin{proof}[Deduction of Theorems~\ref{mainA} and~\ref{mainB} from Theorem~\ref{mainC}]
If a bounded linear operator $T$ is an isomorphic embedding, then
$\|Tu\|\ge\|T^{-1}\|^{-1}\|u\|$ on its nonzero domain, where the
inverse is taken on the range. Part~(i) of Theorem~\ref{mainC}
excludes such a bound for every target in \eqref{target}.
For Theorem~\ref{mainA}, take $C=X$ and use $H=E_j$, $m=\dim E_j+1$
and a singleton $U$ in each summand. Indeed, $E_j$ is complete
and bi-Lipschitz equivalent to a Euclidean space of dimension
strictly less than $m$. The choice $X=\ell_p$, $E_j=\ell_p^j$
and $q=1$ gives the last assertion.

For Theorem~\ref{mainB}, suppose $r_j<d$ for every $j$.
The completed product is $\R^{r_j}\times\overline{U_j}$
and satisfies $(\mathcal C_d)$ with $m=r_j+1$. This excludes~(i),
proving (i)$\Rightarrow$(iii) by contraposition. Conversely,
if $1\le d\le r_j$, choose an affine bi-Lipschitz map $a$ from
the affine hull of $C$ onto a $d$-plane in $\R^{r_j}$ and fix
$u\in U_j$. The closure $D$ of $a(C)$ is a closed convex subset of
that plane. The inverse of $a$ on $a(C)$ extends to a Lipschitz
map $b:D\to\overline C$. With $\pi_D$ the Euclidean nearest-point
projection, the two maps
\[
  i(x)=(a(x),u),\qquad r(z,w)=b(\pi_D z)
\]
are Lipschitz and satisfy $r i(x)=x$ for $x\in C$.
Thus $\wh r\,\wh i=\Id_{\F(C)}$ after identifying the free spaces
of $C$ and $\overline C$. Composing these maps with coordinate
insertion and restriction gives a bounded left inverse in $Z$ and
proves~(ii). Clearly (ii) implies (i). If $d=0$ the source free
space is zero and all three assertions hold.
\end{proof}

\subsection*{Plan of the proof}
Section~\ref{sbox} constructs the common source and the two
oscillatory tests. Section~\ref{sdiag} identifies the part of an
operator that survives uniform convergence of the test functions
and proves its rank bound. Section~\ref{sdecay} turns this bound
into norm convergence and proves Theorem~\ref{mainC}(i).
The passage to unbounded dimensions occurs in
Proposition~\ref{decay}. For Theorem~\ref{mainA} the elementary
rank argument in Remark~\ref{elementary} suffices.
Section~\ref{snuc} proves Theorem~\ref{mainC}(ii) by selecting
independent signs and constructing a left inverse on the full
source space.

\clearpage

\section{A box in the source and two families of signs}\label{sbox}

We work in the completion of the ambient normed space. Set
$D=\{1,\ldots,d\}$ if $d$ is finite and $D=\N$ otherwise.
We equip $Q=[0,1]^D$ with product Lebesgue probability $\mu$.

\begin{lemma}\label{box}
There are unit vectors $v_i$, continuous biorthogonal functionals
$p_i$, positive numbers $a_i$ with $\sum_i a_i<\infty$ and a point
$x_0$ such that
\[
  \Psi(t)=x_0+\sum_{i\in D}a_i t_i v_i,\qquad t\in Q,
\]
is a homeomorphism onto a compact subset of $\overline C$.
Each inverse coordinate is Lipschitz. For $C=\ell_p$ one can use
the standard unit vectors and $a_i=2^{1-i}$.
\end{lemma}
\begin{proof}
At step $i$ the common kernel of the preceding $p_j$ has codimension
at most $i-1$ in $\spn(C-C)$. Choose a unit vector $v_i$ there.
The earlier functionals separate the points of the span of the
preceding vectors, so $v_i$ is independent of them. Define $p_i$
on the enlarged span by $p_i(v_j)=\ind_{\{i\}}(j)$ for $j\le i$
and extend by Hahn--Banach. This gives biorthogonality for all indices.

Since $C-C$ is convex and symmetric, dividing any nonzero finite
linear combination of its elements by the sum of the absolute
coefficients gives an element of $C-C$. Thus we can write
$z_i-y_i=l_i v_i$ with $y_i,z_i\in C$ and $l_i>0$.
Fix $o\in C$ and choose $w_i>0$ with $\sum_iw_i\le1$ and
$\sum_iw_i(\|y_i-o\|+\|z_i-o\|)<\infty$. The partial sums in
\[
 t\longmapsto o+\sum_iw_i\big((1-t_i)(y_i-o)+t_i(z_i-o)\big)
\]
give convex combinations in $C$ and converge uniformly on $Q$.
Take $x_0$ to be the value of the limit at zero and set $a_i=w_i l_i$.
The bound $l_i\le\|y_i-o\|+\|z_i-o\|$ gives summability. The
inverse coordinates $p_i(x-x_0)/a_i$ are Lipschitz, proving
injectivity and continuity of the inverse for the product topology.
In $\ell_p$ we may take $x_0=0$ and use the indicated series directly.
\end{proof}

We identify $Q$ with its image, with metric
$\|\Psi(t)-\Psi(t')\|$ and base point $0$ in the parameters.
On a section parallel to the $i$th axis, a Lipschitz function $f$
has Lipschitz constant at most $a_i\Lip(f)$ in the usual metric of
$[0,1]$. Its section derivative $\partial_i f$ therefore exists
$\mu$-almost everywhere by Fubini, is measurable by difference
quotients and satisfies $\|\partial_i f\|_\infty\le a_i\Lip(f)$.

\subsection{Coordinate derivatives and the free space}
For each $i$ there is a bounded linear map $R_i:L^1(\mu)\to\F(Q)$
satisfying
\begin{equation}\label{Ri}
 \pair{R_i h}{f}=\int_Q h\,\partial_i f\dd\mu .
\end{equation}
The derivative estimate places the right-hand side in
$\Lip_0(Q)^*$ with norm at most $a_i\|h\|_1$. To locate it in
$\F(Q)$, write $\mu_{-i}$ for product measure on the remaining
coordinates $u$ and $t(u,r)$ for the point obtained by inserting
$r$ at position $i$. For a smooth cylindrical $h$, integration by
parts on the absolutely continuous sections of $f$ identifies
the functional with
\[
 \int \big[h(t(u,r))\delta_{t(u,r)}\big]_{r=0}^{r=1}\dd\mu_{-i}(u)
   -\int_Q(\partial_i h)(t)\delta_t\dd\mu(t).
\]
Both are Bochner integrals in $\F(Q)$ by continuity of the
integrands on compact sets. Cylindrical polynomials separate points
and are uniformly dense in $C(Q)$ by Stone--Weierstrass. Hence they
are dense in $L^1(\mu)$, and closedness of $\F(Q)$ proves
\eqref{Ri} for general $h$. In particular, if $f_n\to0$ uniformly
and $\sup_n\Lip(f_n)<\infty$, then $\partial_i f_n\to0$ weak-star
in $L^\infty(\mu)$. Indeed $f_n-f_n(0)$ converges weak-star to zero
in $\Lip_0(Q)$ and we can test it against every $R_i h$.

Put $E=\overline{\spn}\{v_i:i\in D\}$ in the completed ambient
space. For finite $A\subset D$ and $v=\sum_{i\in A}c_i a_i v_i$
write $R_v=\sum_{i\in A}c_i R_i$, distinguishing the vector
subscript $v$ from the coordinate index $i$. Biorthogonality
gives uniqueness of the coefficients. We claim that $\|R_v\|\le\|v\|$. Freeze the variables
outside $A$. The resulting function on $[0,1]^A$ is Euclidean
Lipschitz, since a parameter increment $z$ moves the image by
$\sum_{i\in A}z_i a_i v_i$. At each interior differentiability
point, the difference quotient along $z=\tau(c_i)_{i\in A}$ gives
\[
  \left|\sum_{i\in A} c_i\partial_i f\right|
       \le \Lip(f)\left\|\sum_{i\in A}c_i a_i v_i\right\|.
\]
Rademacher's theorem on the slice and Fubini give this estimate
$\mu$-almost everywhere. Integrating against $h$ yields the claim
by \eqref{Ri}. Thus $v\mapsto R_v$ extends linearly and contractively
to $E$, with values in $\mathcal L(L^1(\mu),\F(Q))$.

\subsection{The choice of directions}
Choose $\lambda_1=1$ and $\lambda_i>0$ so that
$\sum_i\lambda_i\|p_i\|/a_i<\infty$. For the standard box in
$\ell_p$ also take $\lambda_i\le a_i$ for $i>1$. For $s\in I=[0,1]$
put
\begin{equation}\label{directions}
 b_i(s)=\lambda_i s^{i-1},\qquad
 P_s(t)=\sum_i b_i(s)t_i,\qquad
 \ell_s=\left.\sum_i\frac{b_i(s)}{a_i}p_i\right|_E,
\end{equation}
where $b_1(s)=1$. The last series converges uniformly in $s$ in
the dual norm, so $s\mapsto\ell_s$ is norm continuous.
Biorthogonality gives $P_s(t)=\ell_s(\Psi(t)-x_0)$ and hence
$L=\sup_s\Lip(P_s)<\infty$. For each finite $m\le d$ put
$b^{[m]}(s)=(b_1(s),\ldots,b_m(s))$. If $W$ is a proper linear
subspace of $\R^m$, then
\begin{equation}\label{polynomial}
  \#\{s\in I:b^{[m]}(s)\in W\}\le m-1 .
\end{equation}
Indeed, pairing with a nonzero vector in $W^\perp$ gives a nonzero
polynomial of degree at most $m-1$.

Let $\psi(u)=\dist(u,\Z)$ and let $\rho$ be the $1$-periodic
representative of its almost everywhere derivative, equal to $1$
on $[0,1/2)$ and $-1$ on $[1/2,1)$. For $n\ge1$ we use either
of the following prescriptions.
\begin{itemize}
\item For a \emph{fixed parameter} $s$ set $s_n(t)=s$ and
$\chi_n(t)=1$.
\item For a \emph{varying parameter}, write $\{u\}$ for the fractional
part and put
\[
 s_n(t)=\frac{\lfloor n\{nt_1\}\rfloor}{n},\qquad
 \chi_n(t)=\min\{1,n^3\dist(t_1,n^{-2}\Z)\}.
\]
Thus $s_n$ runs through $0,1/n,\ldots,(n-1)/n$ on each successive
block of length $1/n$, with cells of length $1/n^2$.
\end{itemize}
In both cases set
\begin{equation}\label{signs}
 r_n(t)=\rho(2^n P_{s_n(t)}(t)),\qquad
 F_n^\varphi(t)=2^{-n}\chi_n(t)\varphi(s_n(t))
                       \psi(2^n P_{s_n(t)}(t))
\end{equation}
for $\varphi\in C(I)$. In the varying case $\chi_n$ vanishes at cell
boundaries and differs from one only within distance $n^{-3}$ of
either endpoint of each cell. Thus $\|1-\chi_n\|_1\le 2/n$.

\begin{lemma}\label{waves}
For either prescription, $r_n\to0$ weak-star in $L^\infty(\mu)$
and $\liminf_n\|R_1 r_n\|>0$. For every $i\in D$, $a\in L^1(\mu)$,
$\varphi\in C(I)$ and every uniformly Lipschitz sequence $G_n$ on
$Q$ one has
\begin{equation}\label{curl}
 \int_Q a\,\varphi(s_n)r_n
      \big(\partial_iG_n-b_i(s_n)\partial_1 G_n\big)\dd\mu
 \longrightarrow0 .
\end{equation}
\end{lemma}
\begin{proof}
The primitives satisfy $\|F_n^\varphi\|_\infty\le
2^{-n-1}\|\varphi\|_\infty$. Put $B_n=2^{-n-1}n^3$.
For two points in the same cell, the product estimate and
\eqref{directions} give
\[
 |F_n^\varphi(t)-F_n^\varphi(t')|
 \le\|\varphi\|_\infty
 \big(L\|\Psi(t)-\Psi(t')\|+B_n|t_1-t'_1|\big).
\]
For points in different cells each value is bounded in modulus by
$B_n\|\varphi\|_\infty$ times the distance of its first coordinate
to the nearest cell boundary. The sum of the distances is at most
$|t_1-t'_1|$, by choosing a separating boundary. Since
$|t_1-t'_1|\le(\|p_1\|/a_1)\|\Psi(t)-\Psi(t')\|$, the Lipschitz
constants are uniformly bounded. For a fixed parameter the first
estimate holds globally with $B_n$ replaced by zero.

Within each cell $P_{s_n}$ has first derivative one. Conditioning
on the other coordinates, the preimage of the corners of $\psi$
under $2^n P_{s_n}$ is therefore null. The product and chain rules
give, almost everywhere,
\begin{equation}\label{primitive}
 \partial_i F_n^\varphi
    =\chi_n\varphi(s_n)r_n b_i(s_n)+e_{i,n},\qquad
 \|e_{i,n}\|_\infty\le B_n\|\varphi\|_\infty .
\end{equation}
Only differentiation of $\chi_n$ contributes to $e_{i,n}$, so it
vanishes for $i\ne1$. For every $a\in L^1(\mu)$,
$\int_Q|a|(1-\chi_n)\dd\mu\to0$ by truncation, since
$0\le1-\chi_n\le1$ and $\|1-\chi_n\|_1\to0$. Taking $\varphi=1$
and $i=1$, we obtain weak-star convergence of $r_n$ to zero from
that of $\partial_1F_n^1$ and $B_n\to0$. On the other hand,
$r_n^2=1$ gives
\[
   \pair{R_1 r_n}{F_n^1}
   =\int_Q\chi_n\dd\mu+\int_Qr_n e_{1,n}\dd\mu\longrightarrow1 .
\]
The uniform Lipschitz bound yields the asserted lower bound.

For $i\ne1$ use the distributional identity on open two-dimensional
slices in variables $1,i$,
\[
 \partial_1 F\,\partial_iG-\partial_i F\,\partial_1G
   =\partial_1(F\partial_iG)-\partial_i(F\partial_1 G).
\]
For smooth functions the mixed derivatives cancel. For Lipschitz
functions, mollification on interior rectangles gives convergence
of the functions and their first derivatives in $L^2_{\rm loc}$,
hence convergence of each product in $L^1_{\rm loc}$.
Take $F=F_n^\varphi$, $G=G_n$ and test against smooth cylindrical
$a$ supported away from the boundary in the two active variables.
After integration over the remaining coordinates we obtain
\[
 \int_Q a(\partial_1 F\,\partial_iG-\partial_i F\,\partial_1G)\dd\mu
 =\int_Q F(\partial_i a\,\partial_1G-\partial_1 a\,\partial_iG)\dd\mu .
\]
The right-hand side tends to zero since $\|F_n^\varphi\|_\infty\to0$
and both derivatives of $G_n$ are uniformly bounded. The determinant
on the left is uniformly bounded as well. Smooth cylindrical tests
with the stated support condition are dense in $L^1(\mu)$, as one
can multiply cylindrical polynomials by cutoffs tending to one
almost everywhere in the two variables. Thus the left-hand side
tends to zero for all $a\in L^1(\mu)$. Inserting \eqref{primitive}
and using $\int_Q|a|(1-\chi_n)\dd\mu\to0$ proves \eqref{curl}.
For $i=1$ the integrand vanishes.
\end{proof}

\subsection{Averaging the parameter}
Let $K$ be a compact metric space and $\gamma$ a finite positive
measure on $Q\times K$ whose $Q$-marginal is absolutely continuous
with respect to $\mu$. For the varying prescription and
$H\in L^1(\gamma;C(I))$ we have
\begin{equation}\label{avg}
 \int H(t,y,s_n(t))\dd\gamma(t,y)
 \longrightarrow
 \int\!\int_I H(t,y,s)\dd s\dd\gamma(t,y).
\end{equation}
Indeed, evaluation at $s_n(t)$ is measurable by approximation by
simple $C(I)$-valued functions. Both integrals are bounded in
modulus by $\int\|H(t,y,\cdot)\|_\infty\dd\gamma(t,y)$.
By density of simple functions it suffices to treat
$H(t,y,s)=h(t,y)\varphi(s)$ with $h\in L^1(\gamma)$ and
$\varphi\in C(I)$. The image of $h\gamma$ under $(t,y)\mapsto t_1$
has a density $w\in L^1(I)$ by the marginal assumption. Writing
$s_n(u)$ for the parameter at $t_1=u$, we must therefore show
\[
 \int_I w(u)\varphi(s_n(u))\dd u
 \longrightarrow \left(\int_I w(u)\dd u\right)
                    \left(\int_I \varphi(s)\dd s\right).
\]
It suffices by $L^1$ approximation to take $w$ continuous. Replacing
$w$ by its value at the left endpoint of each block changes the
integral by at most $\|\varphi\|_\infty$ times the modulus of
continuity of $w$ at $1/n$. The resulting integral is exactly
\[
 \left(\frac1n\sum_{k=0}^{n-1}w(k/n)\right)
 \left(\frac1n\sum_{j=0}^{n-1}\varphi(j/n)\right),
\]
since every parameter value occurs on one cell in every block.
This proves \eqref{avg}. For fixed $s$ the corresponding identity
holds for each $n$ with Lebesgue measure on $I$ replaced by the
point mass at $s$.

\section{The diagonal part of an operator}\label{sdiag}

Fix a compact pointed metric space $K$ and a bounded operator
$S:\F(Q)\to\F(K)$. For $f\in\Lip(K)$ write $S^*f$ for the
adjoint applied to $f-f(o_K)$. We represent the pairings of
$SR_i$ by divided differences on a compactification of the set of
distinct pairs in $K$. For uniformly null sequences with bounded
Lipschitz constants, only pairs whose endpoints coalesce can
contribute to the limit. We retain the source variable $t$ in
this representation, as the weights in that variable will vary
with the sequence.

\begin{lemma}\label{representation}
There are a finite positive measure $\gamma$ on $Q\times K$, with
$Q$-marginal absolutely continuous with respect to $\mu$, and
linear maps $L_i:\Lip(K)\to L^\infty(\gamma)$, $i\in D$, such that
\begin{align}
  \|L_i f\|_\infty &\le C_i\Lip(f),\qquad
  L_i(fg)=f(y)L_i g+g(y)L_i f,                         \label{leibniz}\\
  L_i f_n &\longrightarrow0\quad\text{weak-star}        \label{weakstar}
\end{align}
whenever $f_n\to0$ uniformly with bounded Lipschitz constants.
For every such sequence and every bounded sequence
$(a_n)$ in $L^\infty(\mu)$, with these weights unrelated to the
side lengths of the box,
\begin{equation}\label{diagonal}
 \pair{SR_i a_n}{f_n}=
 \int_{Q\times K} a_n(t)L_i f_n(t,y)\dd\gamma(t,y)+o(1).
\end{equation}
\end{lemma}
\begin{proof}
If $K$ is a singleton, take $\gamma=0$ and $L_i=0$. Otherwise put
$\sigma_f(y,z)=(f(y)-f(z))/d_K(y,z)$ for $y\ne z$. Let $\Sigma$
be the closure of the set of points $(y,z,(\sigma_f(y,z))_f)$
in the compact Hausdorff space
\[
  K^2\times\prod_{f\in\Lip(K)}[-\Lip(f),\Lip(f)] .
\]
Write $y,z$ for the endpoint maps and $\sigma_f$ for the continuous
coordinates on $\Sigma$. By density, $\|\sigma_f\|_\infty=\Lip(f)$,
the map $f\mapsto\sigma_f$ is linear and
\begin{equation}\label{secant}
  \sigma_{fg}=f(y)\sigma_g+g(z)\sigma_f .
\end{equation}
Also $d_K(y,z)\sigma_f=f(y)-f(z)$ everywhere on $\Sigma$.

On the subspace of $C(Q\times\Sigma)$ consisting of finite sums
$H=\sum_l\alpha_l(t)\sigma_{f_l}$, $\alpha_l\in C(Q)$, define
\[
 \Lambda_i H=\sum_l\int_Q \alpha_l\,\partial_i(S^*f_l)\dd\mu .
\]
To see that this is well defined, we verify the bound
\begin{equation}\label{domination}
 |\Lambda_i H|\le a_i\|S\|\int_Q\sup_{\zeta\in\Sigma}
                                      |H(t,\zeta)|\dd\mu(t).
\end{equation}
For a fixed finite family choose representatives $b_l$ of
$\partial_i(S^*f_l)$. Linearity in $L^\infty(\mu)$ and the
coordinate derivative bound give
\[
 \Big|\sum_l c_l b_l(t)\Big|
 \le a_i\|S\|\Lip\Big(\sum_l c_l f_l\Big)
\]
outside one null set for all rational vectors $(c_l)$ at once.
Both sides are continuous in the coefficients, so at each remaining
$t$ we can take $c_l=\alpha_l(t)$. The Lipschitz constant on the
right then equals $\sup_\zeta|H(t,\zeta)|$. Integration proves
\eqref{domination}, which also gives independence of the chosen sum.

The right side of \eqref{domination} is a continuous seminorm on
$C(Q\times\Sigma)$. Indeed, compactness of $\Sigma$ makes the
supremum continuous in $t$ and it is bounded by $\|H\|_\infty$.
Hahn--Banach yields an extension with
this bound. Represent it by a finite signed regular Borel measure
$\kappa_i$ by the Riesz representation theorem. For
$0\le\alpha\in C(Q)$ the norm of the measure $\alpha(t)\kappa_i$
gives
\[
 \int\alpha(t)\dd|\kappa_i|
 =\sup_{\substack{F\in C(Q\times\Sigma)\\ \|F\|_\infty\le1}}
     \Big|\int\alpha(t)F(t,\zeta)\dd\kappa_i\Big|
 \le a_i\|S\|\int_Q\alpha\dd\mu .
\]
Thus the $Q$-marginal of $|\kappa_i|$ is dominated by
$a_i\|S\|\mu$. Put
\[
 \lambda=\sum_{i\in D}\frac{2^{-i}|\kappa_i|}{1+\|\kappa_i\|},
 \qquad B_i=\frac{d\kappa_i}{d\lambda}.
\]
This finite measure has absolutely continuous $Q$-marginal and
$\|B_i\|_\infty\le 2^i(1+\|\kappa_i\|)$. Testing with
$\alpha(t)\sigma_f$ identifies the $Q$-marginal of
$\sigma_f\kappa_i$ with $\partial_i(S^*f)\mu$ by uniqueness of
measures on $Q$. Hence for all $a\in L^\infty(\mu)$,
\begin{equation}\label{fullrep}
 \pair{SR_i a}{f}
     =\int_{Q\times\Sigma}a(t)B_i(t,\zeta)\sigma_f(\zeta)\dd\lambda.
\end{equation}
The marginal bound makes the choice of a Borel representative of
$a$ immaterial.

On the closed set $\Delta=\{(t,\zeta):y=z\}$ let
$\pi(t,\zeta)=(t,y)$. Set $\gamma=\pi_\#(\lambda|_\Delta)$ and
define $L_i f$ by the Radon--Nikodym identity
\[
 (L_i f)\gamma=\pi_\#(B_i\sigma_f\,\lambda|_\Delta).
\]
The right side has variation dominated by
$\|B_i\|_\infty\Lip(f)\gamma$. Linearity follows by uniqueness,
and in \eqref{secant} both multipliers on $\Delta$ factor through
$\pi$. This proves \eqref{leibniz}. Off $\Delta$ the divided
difference $\sigma_{f_n}$ tends pointwise to zero. The absolute
value of the contribution of this region to \eqref{fullrep} is
bounded by
\[
 \sup_n\|a_n\|_\infty\,\|B_i\|_\infty
      \int_{(Q\times\Sigma)\setminus\Delta}|\sigma_{f_n}|\dd\lambda,
\]
which tends to zero by dominated convergence. The remaining
integral is exactly the one in \eqref{diagonal}.

For $\alpha\in C(Q)$ and $\beta\in\Lip(K)$, the sequence $\beta f_n$
is again uniformly null with bounded Lipschitz constants. Applying
\eqref{diagonal} and \eqref{leibniz} gives
\[
 \int\alpha(t)\beta(y)L_i f_n\dd\gamma
   =\pair{SR_i\alpha}{\beta f_n}
         -\int\alpha(t) f_n(y)L_i\beta\dd\gamma+o(1).
\]
The first term tends to zero by approximating $SR_i\alpha$ in norm
by finite linear combinations of evaluations, and the second by
uniform convergence. The span of these product tests is a unital
point-separating algebra, hence dense in $C(Q\times K)$ by
Stone--Weierstrass and thus in $L^1(\gamma)$. The uniform bound
in \eqref{leibniz} now gives \eqref{weakstar}.
\end{proof}

We next show how the geometry of a compact subset of $K$ restricts
the vectors $(L_1 f,\ldots,L_m f)$. All restrictions below are made
on $(Q\times K,\gamma)$, without taking sections at individual
values of $t$. Measurability of a field of subspaces means
measurability of the entries of the associated orthogonal
projection.

\begin{lemma}\label{rank}
Let $A\subset K$ be nonempty and compact. Suppose that $A$ embeds
bi-Lipschitzly into $H\times U$ with $\Hh^m(H)=0$, $m\in D$,
and $U$ purely $1$-unrectifiable. There is a measurable field
$W(t,y)$ of proper linear subspaces of $\R^m$ on $Q\times A$
such that for each $f\in\Lip(K)$,
\begin{equation}\label{membership}
   (L_1 f,\ldots,L_m f)(t,y)\in W(t,y)
   \quad\text{for $\gamma$-almost every }(t,y)\in Q\times A .
\end{equation}
The field can be chosen independently of $f$.
\end{lemma}
\begin{proof}
Write $L=(L_1,\ldots,L_m)^{\mathsf T}$. We say that an equality
holds \emph{over} $B$ if it holds $\gamma$-almost everywhere on
$Q\times B$.

\smallskip\noindent\emph{Locality.}
Suppose $f$ vanishes near a nonempty closed set $B\subset K$.
For small $r>0$ the function $\chi=(1-\dist(\cdot,B)/r)_+$
satisfies $\chi f=0$ and equals one on $B$. The product rule
gives $Lf=0$ over $B$. If $f$ vanishes only on $B$, the functions
$f_\eta=(f-\eta)_+-(-f-\eta)_+$ vanish near $B$ and have
Lipschitz constants at most $\Lip(f)$. Apply \eqref{weakstar} to
$f_{1/n}-f$ with tests supported on $Q\times B$ to get the same
conclusion. Thus extensions of a given function on $B$ have equal
columns over $B$. McShane extension gives
\[
  \|\ind_{Q\times B} L_i f\|_\infty\le C_i\Lip(f|_B).
\]
In particular $L$ acts linearly on $\Lip(A)$ by extension and
restriction. The product rule is inherited by taking products of
extensions. For \eqref{weakstar}, truncate each McShane extension
to the range $[-\|f_n\|_\infty,\|f_n\|_\infty]$ and extend tests
on $Q\times A$ by zero.

\smallskip\noindent\emph{The vertical factor.}
Write $(h,u):A\to H\times U$ for the embedding and replace $H,U$
by the compact images $h(A),u(A)$. For $y_0\in A$ we claim
\begin{equation}\label{vertical}
    L\big(d_U(u(\cdot),u(y_0))\big)=0\quad\text{over }A .
\end{equation}
A Lipschitz function $b$ on $U$ is locally flat if, for every
$\eta>0$, each point has a neighbourhood on which the restriction
of $b$ has Lipschitz constant at most $\eta$. For such a $b$,
fix $\eta>0$. By compactness we
can cover $U$ by finitely many closed sets contained in such
neighbourhoods. Applying the local bound on their inverse images
gives $\|L_i(b\circ u)\|_\infty\le C_i\eta\Lip(u)$ over $A$.
Hence $L(b\circ u)=0$. For $p=u(y_0)$,
\cite[Theorem~2.1]{AG} provides locally flat $1$-Lipschitz
functions $b_n$ on $U$ with
\[
 d_U(x,p)-1/n\le b_n(x)-b_n(p)\le d_U(x,p)\qquad(x\in U).
\]
Constants have zero column, so \eqref{weakstar} applied to the
difference from the limit after composition with $u$ proves
\eqref{vertical}.

\smallskip\noindent\emph{The horizontal factor.}
For each $g_1,\ldots,g_m\in\Lip(H)$ we claim that the matrix
$G=(L_i(g_j\circ h))_{i,j=1}^m$ is singular over $A$. Otherwise,
choosing Borel representatives and bounding $\|G^{-1}\|$ by
successive integers, we find a Borel subset $B$ of $Q\times A$
of positive measure on which $G$ has bounded inverse. Set
$\tau=\gamma|_B/\gamma(B)$, $g=(g_1,\ldots,g_m)$, $w=g\circ h$
and $\nu=((t,y)\mapsto w(y))_\#\tau$. For $v\in C_c^1(\R^m)$
we have
\begin{equation}\label{inverse}
    G^{-1} L(v\circ w)= (\nabla v)\circ w
    \qquad \tau\text{-almost everywhere}.
\end{equation}
Indeed, for polynomials $P$ the product rule gives
$L(P\circ w)=G((\nabla P)\circ w)$. On a closed box $I$
containing $w(A)$ approximate $v$ and its first derivatives
uniformly by polynomials and their first derivatives. For instance,
after rescaling to the unit cube use tensor Bernstein polynomials.
Their $j$th derivatives are Bernstein averages of the forward
difference quotients in direction $j$, of degree one less in that
variable. These quotients approximate $\partial_j v$ uniformly
on the grid by uniform continuity, and the Bernstein averages of
$\partial_j v$ converge uniformly to it. Since
\[
 \Lip((P-v)\circ w)
   \le \Lip(w)\sup_I|\nabla P-\nabla v|,
\]
the identity passes to the limit in $L^\infty$ by \eqref{leibniz},
giving \eqref{inverse} on $B$.

Now let $v_n\in C_c^1(\R^m)$ tend uniformly to zero with uniformly
bounded Lipschitz constants. For $\phi\in L^1(\nu;\R^m)$,
\eqref{inverse} yields
\[
 \int_{\R^m}\phi\cdot\nabla v_n\dd\nu
 =\int_B \big((G^{-1})^{\mathsf T}\phi(w(y))\big)
                 \cdot L(v_n\circ w)\dd\tau \longrightarrow 0 .
\]
Indeed the multiplier is in $L^1(\tau;\R^m)$ by the pushforward
identity and the inverse bound, so \eqref{weakstar} applies.
Thus the gradient on $C_c^1(\R^m)$ is sequentially closable from
$\Lip(\R^m)$ to weak-star $L^\infty(\nu;\R^m)$ in the sense of
\cite[\S1.1]{ABM}. In fact, for two sequences converging uniformly
to the same function with bounded Lipschitz constants, the
difference of their gradients tends weak-star to zero. By
Alberti, Bate and Marchese \cite[Corollary~1.5(ii)]{ABM} with
$p=\infty$, this forces $\nu$ to be absolutely continuous with
respect to Lebesgue measure. Yet $\nu$ is a probability supported
on $g(H)$, which is compact and Lebesgue null because $g$ is
Lipschitz and $\Hh^m(H)=0$. This proves the claim.

\smallskip\noindent\emph{A common field.}
Choose a dense sequence $(y_j)$ in $A$ and measurable
representatives of the columns
\[
         L\big(d_H(h(\cdot),h(y_j))\big),\qquad j\ge1 .
\]
Their pointwise span $W$ is measurable. Indeed, Gram--Schmidt,
discarding zero residuals, gives measurable projections onto the
successive finite spans. These stabilize at each point to the
projection onto $W$. By the claim all determinants of order $m$
from this countable family vanish outside a single null set.
Redefine $W=\{0\}$ on that null set to make it proper everywhere.

Put $\rho(x,y)=d_H(h(x),h(y))+d_U(u(x),u(y))$. By
\eqref{vertical} each $\rho(\cdot,y_j)$ has column in $W$ almost
everywhere. For $f\in\Lip(A)$ let $c=\Lip_\rho(f)$, which is finite
by the bi-Lipschitz assumption. Take finite $1/n$-nets $E_n$ from
$(y_j)$ in the metric $\rho$ and put
\[
     F_n(y)=\min_{x\in E_n}\big(f(x)+c\rho(y,x)\big).
\]
On each closed set where one term attains the minimum, locality
identifies $LF_n$ with its column. Thus $LF_n\in W$ almost
everywhere. We have $0\le F_n-f\le2c/n$ and $\Lip_\rho(F_n)\le c$,
so the original Lipschitz constants are uniformly bounded as well.
Let $P$ be the measurable orthogonal projection onto $W^\perp$.
Multiplication by $P$ is weak-star continuous on vector-valued
$L^\infty$, since it acts on $L^1$ tests by its transpose.
Consequently $PLF_n=0$ passes to $PLf=0$ by \eqref{weakstar}.
Applying this to restrictions from $K$ proves \eqref{membership}.
\end{proof}

\begin{remark}\label{elementary}
For $H\subset\R^{m-1}$ the gradient theorem can be omitted.
Use the equivalent $\ell_1$ norm on $\R^{m-1}$ throughout the
construction of the columns and the finite nets. Every horizontal
distance is a sum of absolute values of translated coordinate
functions. On the two closed sets where such a function is
nonnegative or nonpositive, locality identifies the column of its
absolute value with the corresponding signed coordinate column.
Thus the horizontal columns lie in the span of at most $m-1$
columns. When the vertical factor is a singleton,
\eqref{vertical} is immediate as well.
\end{remark}

\section{Decay in norm}\label{sdecay}

We first treat functions supported near a compact subset of the
target in Section~\ref{sdiag}. The exceptional parameters must be
chosen before the functions, since the latter will be obtained by
a norming argument that depends on the parameter.

\begin{lemma}\label{local}
Let $S:\F(Q)\to\F(K)$ be as above. Suppose $A\subset K$ is compact
and satisfies $(\mathcal C_d)$. If $f_n$ tend uniformly to zero
on $K$ with bounded Lipschitz constants and vanish whenever
$\dist(y,A)>\eta_n$, where $\eta_n\downarrow0$, then
\begin{equation}\label{localgoal}
    \pair{SR_1(h r_n)}{f_n}\longrightarrow0
    \qquad(h\in L^\infty(\mu)).
\end{equation}
This holds for the varying parameters and for all fixed parameters
outside a countable set independent of $h$, $(f_n)$ and $(\eta_n)$.
\end{lemma}
\begin{proof}
Fix the representation in Lemma~\ref{representation} and put
$z_{i,n}(t,y)=r_n(t)L_i f_n(t,y)$. For each $i$, these functions
are bounded in $L^\infty(\gamma)$ uniformly in $n$. We claim that
\begin{equation}\label{relation}
 \int_{Q\times K} H(t,y,s_n(t))
           \big(z_{i,n}-b_i(s_n)z_{1,n}\big)\dd\gamma
       \longrightarrow0
       \quad\big(H\in L^1(\gamma;C(I))\big).
\end{equation}
First take $H(t,y,s)=a(t)\beta(y)\varphi(s)$ with $a$ continuous,
$\beta$ Lipschitz and $\varphi$ continuous. The products $\beta f_n$
tend uniformly to zero and have bounded Lipschitz constants.
Indeed $\Lip(\beta f_n)\le\|\beta\|_\infty\Lip(f_n)+
\|f_n\|_\infty\Lip(\beta)$. Hence the functions $G_n=S^*(\beta f_n)$
are uniformly Lipschitz on $Q$. Setting
$u_n=a\,\varphi(s_n)r_n$, we obtain from \eqref{curl} and \eqref{Ri}
\[
 \pair{SR_i u_n-SR_1(b_i(s_n)u_n)}{\beta f_n}\longrightarrow0 .
\]
Both input sequences are bounded in $L^\infty(\mu)$, so we may use
\eqref{diagonal} for each pairing. In \eqref{leibniz} the terms
$f_n(y)L_j\beta$ tend to zero in $L^\infty(\gamma)$, leaving
exactly \eqref{relation} for this $H$. The products $a(t)\beta(y)$
span a uniformly dense subspace of $C(Q\times K)$ by Stone--Weierstrass,
hence a dense subspace of $L^1(\gamma)$. Approximating simple
$C(I)$-valued functions proves density of the span of our tests.
The bound $|H(t,y,s_n(t))|\le\|H(t,y,\cdot)\|_\infty$ now gives
\eqref{relation} in full generality.

By locality, $L_1 f_n$ vanishes over each closed set
$\{y:\dist(y,A)\ge\eta_n+1/k\}$, $k\ge1$. Consequently the integral
of $h z_{1,n}$ outside $Q\times A$ tends to zero by dominated
convergence. Here and below $h(t)$ is well defined up to a
$\gamma$-null set by absolute continuity of the $Q$-marginal.
For the $K$-marginal, approximate every member of the countable
Borel cover of $A$ in $(\mathcal C_d)$ from within by compact
sets with errors tending to zero. This gives a countable family
of nonempty compact sets $A_l$ covering $A$ up to a marginal
null set, each satisfying the hypotheses of Lemma~\ref{rank}.

Fix $l$, put $B=Q\times A_l$, and use $m$ and $W$ from that lemma.
Write $P(t,y)$ for the orthogonal projection onto $W(t,y)^\perp$
and $b=b^{[m]}$. For $s\in I$ let
\[
  N_s=\{(t,y)\in B:P(t,y)b(s)=0\}.
\]
By \eqref{polynomial} each point belongs to at most $m-1$ of
these sets. Thus $\sum_{s\in F}\gamma(N_s)\le(m-1)\gamma(B)$
for every finite $F\subset I$. For each $k\ge1$ only finitely
many parameters can satisfy $\gamma(N_s)\ge1/k$. We exclude their
countable union in the fixed case. For the varying prescription
the set of triples with $(t,y)\in N_s$ is measurable and has
$(\gamma|_B)\otimes ds$ measure zero by Fubini's theorem.

To apply this observation we must control the part of $z_{1,n}$
where $P b(s_n)$ is small. In the varying case the preceding
product measure calculation alone does not imply that the set
where $P(t,y)b(s_n(t))=0$ is null for any given $n$. We regularize
the projection test before taking the limit.

Let $a$ be any bounded measurable function on $B$. For $\delta>0$
use in the first $m$ instances of \eqref{relation} the respective
components of the vector
\[
 H(t,y,s)=a(t,y)\frac{P(t,y)b(s)}{|P(t,y)b(s)|^2+\delta}
 \quad ((t,y)\in B),
\]
extended by zero. Each component is measurable as a $C(I)$-valued
map, since evaluations on a countable dense subset of $I$ are
measurable, and its norm is bounded by $\|a\|_\infty/(2\sqrt\delta)$.
By \eqref{membership}, the vector $(z_{1,n},\ldots,z_{m,n})$ lies
in $W$ almost everywhere on $B$, simultaneously for all $n$ by
countability. Its scalar product with $H(t,y,s_n(t))$ vanishes.
Using $\langle Pb,b\rangle=|Pb|^2$ in the sum of the $m$ relations
gives
\[
 \int_B a\,z_{1,n}\frac{|P b(s_n)|^2}{|P b(s_n)|^2+\delta}
            \dd\gamma\longrightarrow0 .
\]
Let $\sigma$ be Lebesgue measure on $I$ in the varying case
and point mass at a nonexcluded $s$ in the fixed case. Subtracting
the displayed integral and applying \eqref{avg} at fixed $\delta$
to the remaining scalar factor yields
\[
 \limsup_n\left|\int_B a\,z_{1,n}\dd\gamma\right|
 \le \|a\|_\infty\sup_n\|z_{1,n}\|_\infty
 \int_B\int_I\frac{\delta}{|P(t,y)b(s)|^2+\delta}
                         \dd\sigma(s)\dd\gamma(t,y).
\]
Indeed the factor, extended by zero off $B$, is a bounded
$C(I)$-valued test. As $\delta\downarrow0$ the double integral
tends to zero by dominated convergence and the calculation for
$N_s$. This also covers $m=1$, when $W=\{0\}$.

Take the union of the exceptional sets over $l$. Only the
representation, the cover and the fields $W$ enter its definition.
On each $Q\times A_l$ use $a(t,y)=h(t)\ind_{A_l\setminus\bigcup_{j<l}A_j}(y)$.
The contribution from the first $p$ pieces tends to zero for
each $p$. The rest is bounded by $\|h\|_\infty\sup_n\|z_{1,n}\|_\infty$
times $\gamma(Q\times(A\setminus\bigcup_{l\le p}A_l))$, which
tends to zero as $p\to\infty$. This proves \eqref{localgoal}
by \eqref{diagonal}.
\end{proof}

\begin{prop}\label{decay}
Let $Z$ be as in \eqref{target} and $T:\F(Q)\to Z$ bounded and
linear. For the varying parameters, and for all fixed parameters
outside a countable set depending on $T$,
\begin{equation}\label{goal}
       \|TR_1(h r_n)\|\longrightarrow0\qquad (h\in L^1(\mu)).
\end{equation}
For each of these fixed parameters one also has
$\|TR_v(h r_n)\|\to0$ for every $v\in E$ and $h\in L^1(\mu)$.
\end{prop}
\begin{proof}
\emph{One summand.}
Suppose first $Z=\F(Y)$. We may take $Y$ complete by passing to
the completion. The set
$\mathcal W=TR_1(B_{L^\infty(\mu)})$ is relatively weakly compact,
since the inclusion into $L^1(\mu)$ factors through the reflexive
space $L^2(\mu)$. Fix $\delta>0$. By the tightness theorem of Aliaga,
No\^us, Petitjean and Proch\'azka \cite[Theorem~2.3]{ANPP}, there is
a compact set $L\subset Y$ containing the base point such that
\[
   \mathcal W\subset\F(L)+\delta B_{\F(Y)} .
\]
To work with a compact target while preserving norms on $\F(L)$,
define
\[
  j:Y\longrightarrow C(L),\qquad
  j(y)(z)=\min\{d_Y(y,z),1+\diam L\}.
\]
The triangle inequality makes $j$ a contraction. For $y,y'\in L$,
evaluation at $z=y$ gives $\|j(y)-j(y')\|_\infty=d_Y(y,y')$.
The functions $j(y)$ are uniformly bounded and $1$-Lipschitz on
$L$, so $K=\overline{j(Y)}$ is compact by Arzel\`a--Ascoli.
Point $K$ at the image of the base point. Put $A=j(L)$,
$J=\wh j:\F(Y)\to\F(K)$ and $S=JT$. The contraction $J$ maps
$\F(L)$ isometrically onto $\F(A)$. For $w\in\mathcal W$ take
$u\in\F(L)$ with $\|w-u\|\le\delta$. Then
$\|w\|\le\|Ju\|+\delta$ and $\|Ju-Jw\|\le\delta$, giving
\begin{equation}\label{transfer}
 \|w\|\le\|Jw\|+2\delta,\qquad
 \dist(Jw,\F(A))\le\delta .
\end{equation}
Restricting the Borel cover of $Y$ to $L$ and applying the isometry
$j|_L$ gives $(\mathcal C_d)$ on $A$. We impose no condition on
the rest of $K$. Fix these data and the exceptional set in
Lemma~\ref{local} for this $\delta$.

Fix $\|h\|_\infty\le1$ and put $w_n=TR_1(h r_n)$. By
Lemma~\ref{waves}, $h r_n$ is weakly null in $L^1(\mu)$, since
multiplying $h$ by any $L^\infty$ test gives an $L^1$ test for $r_n$.
In particular $Jw_n$ is weakly null. Along a subsequence realizing
the upper limit of $\|Jw_n\|$, choose $g_n$ in the unit ball of
$\Lip_0(K)$ with $\pair{Jw_n}{g_n}\ge\|Jw_n\|-1/n$. By compactness
of $K$ and the base point normalization, we may pass to a further
subsequence with $g_n\to g$ uniformly. Keep the original indices
on this subsequence and set $d_n=g_n-g$ there, $d_n=0$ at omitted
indices. Thus $\Lip(d_n)\le2$ and $\|d_n\|_\infty\to0$ on the
full sequence. Put
\[
 \eta_n=1/n+\sup_{k\ge n}\|d_k\|_\infty^{1/2},\qquad
 f_n(y)=\big(1-\dist(y,A)/\eta_n\big)_+\,d_n(y).
\]
Both the scalar cutoff and its complement have values in $[0,1]$
and Lipschitz constant at most $1/\eta_n$. Hence $f_n$ and $d_n-f_n$
have Lipschitz constants at most $2+\|d_n\|_\infty/\eta_n=2+o(1)$.
The latter function vanishes on $A$, so it annihilates $\F(A)$.
By \eqref{transfer},
\[
   |\pair{Jw_n}{d_n-f_n}|\le(2+o(1))\delta .
\]
Lemma~\ref{local} gives $\pair{Jw_n}{f_n}\to0$ and weak convergence
gives $\pair{Jw_n}{g}\to0$. Returning to the norming subsequence,
we obtain $\limsup_n\|Jw_n\|\le2\delta$, hence
$\limsup_n\|w_n\|\le4\delta$.

Use $\delta=1/l$ for $l\in\N$ and take the countable union of the
exceptional sets. Scaling gives \eqref{goal} for all bounded $h$.
For general $h\in L^1(\mu)$, replacing $h$ by a bounded truncation
$h'$ changes the vectors by at most $\|TR_1\|\,\|h-h'\|_1$,
uniformly in $n$ since $|r_n|=1$.

\smallskip
\noindent\emph{Passage to sums.}
The images under $T$ of a countable dense set in $\F(Q)$ have
countable supports since $q<\infty$. Their union supports the
whole range by continuity. Take the union of the exceptional sets
for the corresponding coordinate operators. For every remaining
fixed parameter, and also for the varying parameters, the vectors
$w_n=TR_1(h r_n)$ tend to zero in each coordinate. This suffices
for a finite subsum. Otherwise enumerate the coordinates by $\N$,
writing $P_F$ for restriction to $F\subset\N$ followed by insertion.

If $\|w_n\|\ge3c>0$ infinitely often, start with $N_0=0$ and
choose $n_l$ increasing among these indices so that
$\|P_{[1,N_{l-1}]}w_{n_l}\|<c$. Next choose $N_l>N_{l-1}$ with
$\|P_{(N_l,\infty)}w_{n_l}\|<c$. The block $F_l=(N_{l-1},N_l]$
then carries norm at least $c$. Composing a norming functional
on that block with $P_{F_l}$ gives a norm-one functional $x_l^*$
with $x_l^*w_{n_l}\ge c$. Disjointness gives a bounded map
$D_0:L^1(\mu)\to\ell_q$, $D_0u=(x_l^*TR_1u)_l$, since
\[
 \sum_l |x_l^*TR_1u|^q
 \le\sum_l\|P_{F_l}TR_1u\|^q\le\|TR_1u\|^q.
\]
Write its coordinates as integration against $k_l\in L^\infty(\mu)$.
For every finitely supported rational vector $\alpha$ we have
\[
 \left|\sum_l\alpha_l k_l(t)\right|
 \le \|D_0\|\,\|\alpha\|_{q'}\quad\text{a.e.},
 \qquad 1/q+1/q'=1 .
\]
Here the inequality is the $L^\infty$ bound on $D_0^*\alpha$.
By countability this holds on one conull set. On that set use
continuity on every finite block and finite-dimensional duality
to obtain $\|(k_l(t))_{l=1}^N\|_q\le\|D_0\|$ for every $N$.
This includes $q=1$, where one can simply use the signs of the
first $N$ entries. No norm density assertion in $\ell_\infty$ is
needed. Thus $(k_l(t))_l\in\ell_q$ and $k_l(t)\to0$
almost everywhere. Since $\|D_0\|\,|h|$ is an integrable majorant,
dominated convergence gives the contradiction
\[
   c\le x_l^*w_{n_l}\le\int_Q |h|\,|k_l|\dd\mu\longrightarrow0 .
\]

\smallskip
\noindent\emph{All directions for fixed $s$.}
Choose unit-ball functionals $x_n^*\in Z^*$ norming the vectors
$T(R_i-b_i(s)R_1)(h r_n)$. The functions $G_n=T^*x_n^*$ have
Lipschitz constants at most $\|T\|$. In \eqref{curl} use these
functions with $a=h$ and $\varphi=1$. By \eqref{Ri} the integral
equals the norm of the indicated vector. Together with \eqref{goal}
this gives decay for each $R_i$, hence for $R_v$ on the finite span.
For arbitrary $v\in E$, approximation by $v'$ in that span costs
at most $\|T\|\|v-v'\|\|h\|_1$ uniformly in $n$, by the bound
on $R_{v-v'}$. This requires no further exceptions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mainC}(i)]
Use the varying parameters and regard $R_1r_n$ as elements of
$\F(C)$ via the isometric inclusion of $\F(Q)$ in $\F(\overline C)$.
These elements are weakly null by \eqref{Ri} and Lemma~\ref{waves}.
The same lemma bounds their norms away from zero after deleting
finitely many terms. Normalize the remaining vectors to obtain
$(u_n)$. For any target \eqref{target} and any bounded $T:\F(C)\to Z$,
Proposition~\ref{decay} with $h=1$ applies to the restriction of $T$
to this same $\F(Q)$ and gives $\|Tu_n\|\to0$.
\end{proof}

\section{Simultaneous nuclear restrictions}\label{snuc}

We now fix a single parameter for an entire countable family of
operators. The fractional part of the corresponding phase has
uniform distribution. Its binary digits supply independent signs,
so passing to a subsequence leaves their joint distribution
unchanged. We first give the selection argument in $L^1=L^1(I)$.
For related constructions using successive sign splittings, see
\cite[Lemma~2.3]{KKW}.

\begin{lemma}\label{walsh}
Let $A_k:L^1\to Z_k$ be bounded linear operators into Banach spaces,
$k\ge1$, and put $\rho_n(u)=\rho(2^nu)$ for $u\in I$. Suppose that
\begin{equation}\label{signlimit}
       \|A_k(g\rho_n)\|\longrightarrow0
       \qquad(k\ge1,\ g\in L^1).
\end{equation}
For a finite set $F\subset\N$ and $\alpha>0$ there are contractions
$J_0,P_0:L^1\to L^1$ with $P_0J_0=\Id$ such that every $A_kJ_0$
is nuclear and $\|A_kJ_0\|_{\nuc}<\alpha$ for $k\in F$.
\end{lemma}

\begin{proof}
Except on a null set of dyadic rationals, $\rho_n$ reads the
$(n+1)$st binary digit, with $0$ read as $1$ and $1$ as $-1$.
Thus the $\rho_n$ are independent symmetric signs. Inductively
select $n_1<n_2<\cdots$ and write $\theta_l=\rho_{n_l}$. At stage
$l$ require
\begin{equation}\label{selection}
  \Big\|A_k\Big(\theta_l\prod_{j\in D}\theta_j\Big)\Big\|
      \le\alpha\,4^{-l}
 \quad\big(k\in F\cup\{1,\ldots,l\},\ D\subset\{1,\ldots,l-1\}\big).
\end{equation}
For each of the finitely many sets $D$, the earlier product
is now a fixed bounded function, equal to $1$ when $D$ is empty.
Thus \eqref{signlimit} allows all the conditions to be met at once.

Use binary expansion to identify the domain of $J_0$ with $L^1$
of the fair product measure on $\Omega=\{-1,1\}^{\N}$. The map
$\Theta:I\to\Omega$ defined by $\Theta=(\theta_2,\theta_3,\ldots)$
has this product distribution. Consequently $D_\Theta g=g\circ\Theta$
is an isometry onto $L^1(\sigma(\Theta))$. To see surjectivity,
the image contains the simple functions of finitely many of the tail
signs and is closed. Put
\[
  J_0 g=\theta_1D_\Theta g,\qquad
  P_0 h=D_\Theta^{-1}\mathbb E(\theta_1 h\mid\sigma(\Theta)).
\]
Conditional expectation is contractive and $\theta_1^2=1$, so
$P_0$ is contractive and $P_0J_0=\Id$.

For finite $B\subset\N$ let $w_B(\omega)=\prod_{j\in B}\omega_j$.
Every $J_0w_B=\theta_1\prod_{j\in B}\theta_{j+1}$ contains a
selected sign, including when $B$ is empty. This explains the
factor $\theta_1$ in the definition of $J_0$. There are at most
$2^{l-1}$ such products with largest index $l$. Therefore, for
$k\in F$, \eqref{selection} gives
\[
 \sum_{B\ \mathrm{finite}}\|A_kJ_0w_B\|
       \le\alpha\sum_{l\ge1}2^{l-1}4^{-l}=\alpha/2 .
\]
For any other fixed $k$ only the finitely many products with
largest index less than $k$ escape the estimate. The series
\begin{equation}\label{walshseries}
     g\longmapsto
     \sum_{B\ \mathrm{finite}}\left(\int_\Omega g w_B\right) A_kJ_0w_B
\end{equation}
thus defines a nuclear operator, since each coefficient functional
has norm one. By orthogonality the operator agrees with $A_kJ_0$
on every $w_B$. The functions of the first $l$ coordinates form a
$2^l$-dimensional space with the $2^l$ corresponding characters as
a basis. Taking the union over $l$ gives density in $L^1(\Omega)$,
so \eqref{walshseries} equals $A_kJ_0$ on all of $L^1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mainC}(ii)]
Apply Proposition~\ref{decay} to the restrictions of the $T_k$ to
$\F(Q)$. Choose $s\in I$ outside the countable union of the
exceptional sets. Write $P=P_s$, $\ell=\ell_s$ and $p(t)=\{P(t)\}$.

\smallskip\noindent\emph{The first embedding.}
For each fixed choice $t'$ of the other coordinates, the function
$P(t_1,t')$ is $t_1+c(t')$. Translation modulo one preserves
Lebesgue measure. Integrating first in $t_1$ gives, for $g\in L^1$,
\begin{equation}\label{uniform}
  \int_Q g(p(t))\dd\mu(t)=\int_I g(u)\dd u,\qquad
  r_n(t)=\rho_n(p(t)).
\end{equation}
The second identity uses periodicity and the fact that $2^n$
is an integer. In particular $g\mapsto g\circ p$ is a well-defined
isometry into $L^1(\mu)$.

Since $\ell(a_1v_1)=1$, we can choose a unit vector $v\in E$
with $\ell(v)>\|\ell\|/(1+\eps)$. Define
\[
  U_0g=R_v(g\circ p)\in\F(Q)\subset\F(C).
\]
The bound on $R_v$ gives $\|U_0\|\le1$. For $A_k=T_kU_0$ one has
\[
 A_k(g\rho_n)=T_k R_v\big((g\circ p)r_n\big)
           \longrightarrow0\quad\text{in norm}
\]
by the last assertion of Proposition~\ref{decay}. This is
\eqref{signlimit} for the family $(A_k)$.

\smallskip\noindent\emph{A left inverse on the whole space.}
Extend $\ell$ by Hahn--Banach to the completed ambient space with
the same norm. The resulting affine function
$P(x)=\ell(x-x_0)$ on $\overline C$ agrees with the phase on $Q$.
Although taking the fractional part introduces jumps, integration
against a periodic function gives a Lipschitz map into $L^1$.
More precisely, let $e_z$ be $\ind_{[0,z)}$ for $z\ge0$ and
$-\ind_{[z,0)}$ for $z<0$. Set
\[
  B(z)(u)=\sum_{j\in\Z}e_z(u+j),\qquad 0\le u<1 .
\]
For each $z$ only finitely many terms are nonzero. Splitting
the real line into unit intervals yields
\[
 \|B(z)-B(z')\|_1\le\int_\R|e_z-e_{z'}|=|z-z'|,
 \qquad
 \pair{B(z)}{a}=\int_0^z a(\{u\})\dd u
 \quad(a\in L^\infty(I)).
\]
Linearize $B\circ P$ at $x_0$ to obtain $V':\F(C)\to L^1$
of norm at most $\|\ell\|$. We use here the identification with
$\F(\overline C)$, since $x_0$ may belong only to the closure.

Let $a$ be a continuous $1$-periodic function and put
$A(z)=\int_0^z a(u)\dd u$. Then $(V')^*a=A\circ P$ modulo constants.
For $h\in L^1(\mu)$ the chain rule on coordinate sections gives
\[
 \pair{R_i h}{A\circ P}
     = b_i(s)\int_Q h(t)a(p(t))\dd\mu(t).
\]
Since $R_i=R_{a_i v_i}$ and $\ell(a_i v_i)=b_i(s)$, linearity
and norm continuity in $v$ give
\begin{equation}\label{chain}
    \pair{R_v h}{A\circ P}
       =\ell(v)\int_Q h(t)a(p(t))\dd\mu(t).
\end{equation}
Apply \eqref{chain} with $h=g\circ p$ and use \eqref{uniform}.
We get $\pair{V'U_0g}{a}=\ell(v)\int_I g a$. Continuous periodic
tests separate $L^1(I)$, since they include the extensions of all
continuous functions compactly supported in $(0,1)$. It follows that
\[
 V_0=V'/\ell(v),\qquad V_0U_0=\Id,\qquad
 \|V_0\|\le\|\ell\|/\ell(v)<1+\eps .
\]

If $E$ is reflexive, weak compactness of the closed unit ball
gives a unit $v$ with $\ell(v)=\|\ell\|$. This applies for finite
$d$ and for the standard boxes in $\ell_p$, $1<p<\infty$.
For $C=\ell_1$ the coefficients $b_i(s)/a_i$ on the standard box
have modulus at most one by the choice of $\lambda_i$, and the first
coefficient is one. Hence $\ell(e_1)=\|\ell\|=1$. In each of these
cases $V_0$ can be chosen contractive.

\smallskip\noindent\emph{Simultaneous selection.}
Take $\alpha=\eps/(1+\eps)$ in Lemma~\ref{walsh} and put
\[
 U=U_0J_0,\qquad V=P_0V_0 .
\]
We have $VU=P_0J_0=\Id$, $\|U\|\le1$ and $\|V\|\le1+\eps$.
Thus $U(L^1)$ is closed and $UV$ is a projection onto it.
Each $T_kU=A_kJ_0$ is nuclear. On the subspace with its inherited
norm we have $T_k|_{U(L^1)}=(T_kU)(V|_{U(L^1)})$.
Precomposing every coefficient functional in a nuclear
representation by $V|_{U(L^1)}$ yields
\[
  \big\|T_k|_{U(L^1)}\big\|_{\nuc}
          \le\|T_kU\|_{\nuc}\|V\|<\eps\qquad(k\in F).
\]
Finally, if $V$ is contractive, then
$\|g\|_1=\|VUg\|_1\le\|Ug\|\le\|g\|_1$, so $U$ is isometric
and the nonzero projection $UV$ has norm one.
\end{proof}

\section{Consequences and limits of the argument}\label{end}

\subsection*{The two preduals}
The proof gives a direct answer to the question about point
evaluations at the beginning of the article.

\begin{cor}\label{dual}
For $C$ and $Z$ as in Theorem~\ref{mainC}, no bounded linear
surjection $S:Z^*\to\Lip_0(C)$ is weak-star continuous for the
canonical preduals. In fact, for every such $S$ there is $x\in C$
such that $S^*\delta_x$ does not belong to the canonical copy
of $Z$ in $Z^{**}$.
\end{cor}
\begin{proof}
Suppose $S^*\delta_x\in Z$ for all $x\in C$. By closedness and
density of the span of evaluations this gives an operator
$D=S^*|_{\F(C)}:\F(C)\to Z$. By the open mapping theorem there
exists $K<\infty$ such that each $f$ in the unit ball of
$\Lip_0(C)$ has the form $Sy^*$ with $\|y^*\|\le K$. It follows that
\[
  \|u\|=\sup_{\Lip(f)\le1}|\pair{u}{f}|
        \le K\|Du\|\qquad(u\in\F(C)),
\]
contrary to Theorem~\ref{mainC}(i). If $S$ were weak-star
continuous, each scalar map $y^*\mapsto(Sy^*)(x)$ would be
weak-star continuous and hence represented by an element of $Z$.
\end{proof}

For instance, take an infinite-dimensional Banach space $X$ with
a Schauder basis and let $E_n$ be its initial spans. By
\cite[Theorem~3.1]{CCD}, the duals of $\F(X)$ and
$Y=(\bigoplus_n\F(E_n))_{\ell_1}$ are isomorphic. The corollary
applies to every isomorphism from $Y^*$ onto $\Lip_0(X)$.

\subsection*{Dunford--Pettis stability}
Recall the sequential formulation of the Dunford--Pettis property.
A Banach space $X$ has this property if $x_n^*(x_n)\to0$ whenever
$(x_n)$ and $(x_n^*)$ are weakly null in $X$ and $X^*$,
respectively. Suppose each
$X_j$ has this property and $x_n\to0$ weakly in
$X=(\bigoplus_{j\ge1}X_j)_{\ell_1}$. The tails of $x_n$ tend to
zero uniformly in $n$. Otherwise, for some $c>0$ one could
successively select a subsequence $x_{n_l}$ and disjoint finite
intervals $F_l$ with $\|P_{F_l}x_{n_l}\|>c$, since the tails of
each individual vector tend to zero. Choose norm-one functionals
$f_l$ on these blocks norming $P_{F_l}x_{n_l}$. Then
$x\mapsto(f_l(P_{F_l}x))_l$ is a contraction into $\ell_1$ and
the images of $x_{n_l}$ have norms greater than $c$, contradicting
the Schur property. If $x_n^*\to0$ weakly in $X^*$, its restriction
to each coordinate is weakly null. Hence $x_n^*(P_{[1,N]}x_n)\to0$
for each $N$ by the Dunford--Pettis property of the coordinates.
Uniform boundedness of $(x_n^*)$ and the tail estimate give
$x_n^*(x_n)\to0$, as required. This applies to $Y_1$, since each
$\ell_1^n$ is bi-Lipschitz equivalent to $\R^n$.

\subsection*{Why the direction must vary}
Assume $d\ge2$ and fix $s$. Extend $P_s$ to $\overline C$ as in
Section~\ref{snuc} and take its linearization into $\F(\R)$.
The underlying metric space $\R$ satisfies $(\mathcal C_d)$ with
$m=2$, so $\F(\R)$ is an admissible one-summand target. For the signs
with this fixed parameter, the function
$f_n(z)=2^{-n}\psi(2^nz)$ is $1$-Lipschitz and
\[
   \pair{\wh P_sR_1r_n}{f_n}
     =\int_Q r_n\,\partial_1(f_n\circ P_s)\dd\mu
     =\int_Q r_n^2\dd\mu=1 .
\]
Thus every fixed direction in the construction admits an operator
that detects it. The varying choice in Theorem~\ref{mainC}(i)
avoids this dependence on the operator. When $d=1$, every piece
in $(\mathcal C_d)$ has $m=1$. Then $W=\{0\}$ and $b^{[1]}=1$
in Lemma~\ref{local}, so there are no exceptional parameters.
In fact the signs are independent of $s$ in this case.

\subsection*{Other sums}
The free space of a two-point metric space is one-dimensional and
its metric space satisfies $(\mathcal C_d)$ for every $d\ge1$.
A countable $\ell_\infty$-sum of such free spaces contains an
isometric copy of every separable Banach space. Indeed, choose
norming functionals for a dense sequence in its unit sphere and
take the sequence of their values. The supremum of these values in
modulus is the norm, by approximation on the sphere.

Even a $c_0$-sum of these same summands prevents the universal
sequence conclusion for separable sources. Let $(x_n)$ be a
normalized weakly null sequence in a separable Banach space $X$.
Take norm-one functionals $x_n^*$ with $x_n^*(x_n)=1$. By weak-star
compactness and metrizability of the dual unit ball there is a
subsequence $x_{n_k}^*\to x^*$ weak-star. Then
\[
  Tx=\big((x_{n_k}^*-x^*)(x)\big)_k
\]
defines a map $X\to c_0$ of norm at most two, and
$\liminf_k\|Tx_{n_k}\|\ge\lim_k|1-x^*(x_{n_k})|=1$.
In particular no normalized weakly null
sequence works for all such operators.

\end{document}